\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conj}[theorem]{Conjecture}
\numberwithin{equation}{section}
\hypersetup{pdftitle={A proof of the Conlon-Fox-Sudakov conjecture on books and triangles},
	pdfsubject={Extremal graph theory},
	pdfkeywords={book number, triangles, Mantel's theorem, stability, flag algebras}}
\DeclareMathOperator{\dist}{dist}
\newcommand{\E}{\mathbb{E}}
\newcommand{\T}{T_2}
\newcommand{\pr}{\mathcal{P}}
\newcommand{\Orb}{\mathcal{O}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\half}{\tfrac12}
\begin{document}
	\begin{center}
		{\LARGE A proof of the Conlon--Fox--Sudakov conjecture\\on books and triangles\par}
		\bigskip
		{\large Liping Zhang$^{a}$, Qinghai Liu$^{a,c,*}$, Menghan Ma$^{a}$, Jinze Hu$^{a}$, Yanmei Hong$^{b,c}$\par}
		\medskip
		{\small\itshape $^a$Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian 350108, China}\par
		{\small\itshape $^b$Key Laboratory for Operations Research and Cybernetics of Fujian Universities}\par
		{\small\itshape $^c$School of Mathematics and Statistics, Fuzhou University, Fuzhou, Fujian 350108, China}\par
	\end{center}
	\insert\footins{%
		\normalfont\footnotesize
		\hsize=\columnwidth
		\parindent=0pt
		\raggedright
		$^{*}$Corresponding author: \mbox{Q.~Liu (\texttt{qliu@fzu.edu.cn})}.
		\mbox{L.~Zhang (\texttt{lzhang@fzu.edu.cn})}, \mbox{M.~Ma (\texttt{mmhhh@fzu.edu.cn})},
		\mbox{J.~Hu (\texttt{hujinze@fzu.edu.cn})}, \mbox{Y.~Hong (\texttt{yhong@fzu.edu.cn})}\par\par
	}
	\begin{abstract}
		We prove the Conlon--Fox--Sudakov conjecture on books and triangles
		and strengthen the bound above Mantel's threshold. Fix positive integers $n,b$ with
		$n/6\le b<n/4$. Suppose that a graph of order $n$ has
		$\lfloor n^2/4\rfloor+q$ edges, where $q\ge0$ and $t>0$ triangles.
		If no edge lies in more than $b$ triangles, then
		$t\ge b^2(n-4b)+bq$. Moreover, equality holds only at $q=0$, where a
		specific blow-up of the triangular prism is the unique minimizer
		up to isomorphism. We also prove two sharp stability bounds.
		Let $\delta=1-b^2(n-4b)/t$. It takes $O(\delta n^2)$ edge edits
		to obtain a prism blow-up and $O(\sqrt{\delta}\,n^2)$ to obtain
		the extremal graph. Both exponents are optimal even for $q=0$.
		
	\end{abstract}
	
	{\small
		\noindent\textit{Keywords.} Extremal graph theory, book number, triangles, stability, flag algebras.\par
		\noindent\textit{2020 Mathematics Subject Classification.} 05C35.\par
	}
	
	\section{Introduction}\label{sec:intro}
	
	Let $\T(n)=K_{\lfloor n/2\rfloor,\lceil n/2\rceil}$ and
	let $t_2(n)=\lfloor n^2/4\rfloor$ be its number of edges. For $n\ge3$, adding an edge
	inside a part of size $\lceil n/2\rceil$ creates exactly
	$\lfloor n/2\rfloor$ triangles, all through the new edge.
	How much does the minimum triangle count increase if we restrict
	the number of triangles through each edge?
	Write $e(G)$ and $t(G)$ for the numbers of edges and triangles in $G$,
	respectively. Any $k$ distinct triangles through a fixed edge form
	a \emph{book of size $k$}. We call the largest such $k$ the
	\emph{book number} of $G$ and denote it by $b(G)$. We take $b(G)=0$
	if $G$ is triangle-free.
	
	By Mantel's theorem~\cite{Mantel}, $\T(n)$ is the only triangle-free graph
	of order $n$ with $t_2(n)$ edges, up to isomorphism.
	Among graphs of order $n$ with $e(G)>t_2(n)$, the example above
	minimizes $t(G)$.
	Rademacher proved the lower bound $t(G)\ge\lfloor n/2\rfloor$ for
	even $n$ in unpublished work.
	Erd\H{o}s~\cite{Erdos55} gave a proof for all $n$.
	The same edge condition also forces a large book.
	Erd\H{o}s~\cite{Erdos} obtained $b(G)\ge n/6-O(1)$.
	The strict bound $b(G)>n/6$ is due independently to
	Edwards~\cite{Edwards} and Khad\v{z}iivanov and Nikiforov~\cite{KN}.
	We shall use Edwards' stronger inequality
	$b(G)\ge 2e(G)/n-n/3$ for $e(G)>n^2/4$.
	At $e(G)=t_2(n)$, the value $b(G)=n/6$ is attainable when
	$6\mid n$.
	
	Let $t(n,b)$ denote the least value
	of $t(G)$ subject to $|V(G)|=n$, $e(G)=t_2(n)+1$ and $b(G)\le b$,
	provided such a graph exists. We may replace the edge condition by
	$e(G)>t_2(n)$, since edge deletions increase neither $t(G)$ nor $b(G)$.
	To see why $n/4$ matters, consider the following variant of
	Mubayi's construction~\cite{Mubayi}. For
	$n\ge3$, let $m=\lfloor n/2\rfloor$ and add a vertex $v$ to $\T(n-1)$.
	Give $v$ exactly $k$ neighbors in a part of size $m$ and $m+1-k$
	in the other part, where $(m+1)/2\le k\le m$.
	This gives $t_2(n)+1$ edges for either parity of $n$.
	Every triangle consists of $v$ and one neighbor in each part.
	Thus $t(G)=k(m+1-k)$ and $b(G)=k>n/4$.
	
	For fixed $1/4<\beta<1/2$, let $k=\lceil\beta n\rceil-1$.
	Combining this construction with Mubayi's lower
	bound~\cite{Mubayi} gives
	$t(n,k)\sim\beta(1/2-\beta)n^2$ as $n\to\infty$.
	For fixed $1/6<\beta<1/4$ and the same choice of $k$,
	Mubayi~\cite{Mubayi} proved that $t(n,k)\ge c_\beta n^3$
	for some $c_\beta>0$ and all sufficiently large $n$.
	Now every set meeting all the triangles has at least $2c_\beta n$
	vertices, since each vertex lies in fewer than $n^2/2$ triangles.
	Mubayi~\cite{Mubayi} asked for the leading constant
	in the cubic range. An earlier preprint~\cite{MubayiPre}
	contains a construction closely related to $S_{b,n}$ in
	Figure~\ref{fig:prism}. Conlon, Fox, and Sudakov allowed the edge
	count to drop to $t_2(n)$ and asked for the smallest positive
	triangle count. By Mantel's theorem this excludes precisely $\T(n)$.
	
	\begin{conj}[{Conlon, Fox, and Sudakov~\cite{CFS}}]\label{conj:cfs}
		For positive integers $n,b$ with $n/6\le b<n/4$, the minimum
		of $t(G)$ over graphs of order $n$ satisfying $e(G)\ge t_2(n)$,
		$b(G)\le b$ and $t(G)>0$ is $b^2(n-4b)$. Up to isomorphism,
		$S_{b,n}$ is the unique minimizer.
	\end{conj}
	
	Two cases were settled in~\cite[Theorems~1.2 and~1.3]{CFS},
	namely $0.2495n\le b<n/4$ and $b=n/6$. The authors assumed
	$e(G)\ge n^2/4$ and noted that their arguments also work with
	the rounded bound $t_2(n)$. Chen, Ma, and Wang~\cite{CMW}
	extended the second case to $0\le b-n/6\le\varepsilon n$ for some
	absolute constant $\varepsilon>0$.
	We settle the conjecture throughout the range and quantify the
	contribution of the edges in excess of $t_2(n)$.
	
	\subsection{The extremal graph}
	
	We derive the construction in~\cite{CFS} by first counting
	the edges needed to reach $t_2(n)$. Fix $n,b$ as in
	Conjecture~\ref{conj:cfs} and let $s=n-4b$.
	Start with disjoint copies of $K_{2b,2b}$ and $\T(s)$.
	Since $t_2(n)=4b^2+t_2(s)+2bs$, it suffices to give each vertex
	of $\T(s)$ exactly $2b$ neighbors in $K_{2b,2b}$.
	
	Suppose that such a vertex has neighbors in both parts of $K_{2b,2b}$.
	If it has more than $b$ in one part, each edge from it to the other
	part lies in more than $b$ triangles. Thus the book bound forces $b$ neighbors
	in each part. These neighbors account for $b^2$ triangles through
	the vertex.
	
	To avoid further triangles, give adjacent vertices of $\T(s)$
	disjoint neighborhoods in $K_{2b,2b}$. Split one part of $K_{2b,2b}$
	into $U_1,V_2$ and the other into $U_2,V_1$, all of size $b$.
	Let $U_3,V_3$ be the parts of $\T(s)$, with $|U_3|\le |V_3|$.
	Join every vertex of $U_3$ to all of $U_1\cup U_2$ and every vertex
	of $V_3$ to all of $V_1\cup V_2$. This gives $S_{b,n}$.
	
	\begin{figure}[htbp]
		\centering
		\begin{minipage}{.52\linewidth}\centering
			\begin{tikzpicture}[scale=.9,baseline=(current bounding box.center),
			vertex/.style={circle,draw=black,fill=white,inner sep=1pt,minimum size=7.2mm,font=\small}]
			\coordinate (a) at (-2.15,1);
			\coordinate (b) at (-2.15,-1);
			\coordinate (c) at (-.62,0);
			\coordinate (d) at (2.15,1);
			\coordinate (e) at (2.15,-1);
			\coordinate (f) at (.62,0);
			\draw[line width=.8pt] (a)--(b)--(c)--cycle (d)--(e)--(f)--cycle;
			\draw[dash pattern=on 3.2pt off 2.3pt,line width=.75pt] (a)--(d) (b)--(e) (c)--(f);
			\foreach \pt/\lab in {a/U_1,b/U_2,c/U_3,d/V_1,e/V_2,f/V_3}
			\node[vertex] at (\pt) {$\lab$};
			\end{tikzpicture}
		\end{minipage}
		\begin{minipage}{.42\linewidth}\centering
			\renewcommand{\arraystretch}{1.17}
			\begin{tabular}{ccc}
				\toprule
				$i$ & $|U_i|$ & $|V_i|$\\
				\midrule
				1 & $b$ & $b$\\
				2 & $b$ & $b$\\
				3 & $\lfloor s/2\rfloor$ & $\lceil s/2\rceil$\\
				\bottomrule
			\end{tabular}
		\end{minipage}
		\caption{The prism and the class sizes defining $S_{b,n}$ for
			$s=n-4b$. Dashed edges join matched classes.}
		\label{fig:prism}
	\end{figure}
	
	The graph in Figure~\ref{fig:prism} is the \emph{triangular prism}
	$\pr$. It consists of two vertex-disjoint triangles, called
	\emph{layers}, and a perfect matching between them.
	To form a \emph{blow-up} of a graph $F$, take pairwise disjoint
	independent sets $W_x$, one for each $x\in V(F)$. For each
	$xy\in E(F)$, add all edges between $W_x$ and $W_y$.
	The sets $W_x$ are the \emph{classes} of the blow-up and may
	be empty~\cite[p.~131]{PST}.
	In a blow-up of $\pr$, write $U_1,U_2,U_3$ for the classes in one
	layer and $V_1,V_2,V_3$ for those in the other. We call $U_i,V_i$
	a \emph{matched pair}. The class sizes in Figure~\ref{fig:prism}
	give $S_{b,n}$.
	
	Every triangle lies in one layer and uses one vertex from each of
	its three classes. Thus $t(S_{b,n})=b^2(|U_3|+|V_3|)=b^2s$.
	Since $1\le s\le2b$, every class has size at most $b$.
	An edge between $V_2$ and $V_3$ lies in exactly $|V_1|=b$
	triangles, so $b(S_{b,n})=b$. At $b=n/6$ all six classes have
	the same size.
	
	\subsection{Main results}
	
	\begin{theorem}\label{thm:main}
		Fix positive integers $n,b$ with $n/6\le b<n/4$.
		Let $G$ be a graph of order $n$. Suppose that $G\not\cong\T(n)$,
		$b(G)\le b$ and $e(G)=t_2(n)+q$ for some $q\ge0$.
		Then $t(G)\ge b^2(n-4b)+bq$.
		Equality holds precisely when $q=0$ and $G\cong S_{b,n}$.
	\end{theorem}
	
	For $q>0$, integrality gives $t(G)-t(S_{b,n})\ge bq+1$.
	We deduce the leading constant in Mubayi's problem by taking $q=1$.
	The strict inequality $b(G)<\beta n$ corresponds to
	$b=\lceil\beta n\rceil-1$.
	
	\begin{corollary}\label{cor:mubayi}
		Fix $\beta\in(1/6,1/4)$ and choose an integer $b=b(n)$ such that
		$b=\beta n+O(1)$. Then
		\[
		t(n,b)=\beta^2(1-4\beta)n^3+O(n^2).
		\]
	\end{corollary}
	\begin{proof}
		For all sufficiently large $n$, we have $n/6\le b-1<b<n/4$.
		Theorem~\ref{thm:main} with $q=1$ gives $t(n,b)\ge b^2(n-4b)+b+1$.
		For the upper bound, use Conlon, Fox, and Sudakov's
		construction~\cite{CFS} with parameter $b-1$. For either
		parity of $n$, their bounds imply $t(n,b)\le (b-1)^2(n-4b+4)+n$.
		Substituting $b=\beta n+O(1)$ in both bounds proves the result.
	\end{proof}
	
	How many edges must we edit if the triangle count is close to the
	minimum? For $0<b-n/6\le\varepsilon n$, Chen, Ma, and
	Wang~\cite{CMW} studied graphs satisfying
	the hypotheses of Theorem~\ref{thm:main} and $t(G)\le t(S_{b,n})$.
	They showed that after deleting $O(\varepsilon^{1/12}n)$ vertices,
	one can obtain a prism blow-up by adding edges.
	
	We allow $t(G)$ to exceed $t(S_{b,n})$ and bound the edit distance
	in terms of the relative excess throughout the conjectured range.
	The cost depends on whether we prescribe
	the sizes of the six classes. Let $\pr_n$ consist of all prism
	blow-ups of order $n$. For graphs $G,H$ of the same order,
	their \emph{edit distance} $\dist(G,H)$ is the minimum number of edge
	additions and deletions that turn $G$ into a copy of
	$H$~\cite{PST}. For a nonempty family $\mathcal F$ of such graphs, let
	$\dist(G,\mathcal F)=\min_{H\in\mathcal F}\dist(G,H)$.
	
	\begin{theorem}\label{thm:stability}
		Under the hypotheses of Theorem~\ref{thm:main}, let
		$\delta=1-t(S_{b,n})/t(G)$. Then
		\[
		\dist(G,\pr_n)=O(\delta n^2)
		\qquad\text{and}\qquad
		\dist(G,S_{b,n})=O(\sqrt{\delta}\,n^2).
		\]
		The implicit constants are absolute. Neither exponent can be
		increased uniformly over $n/6\le b<n/4$, even when $q=0$.
	\end{theorem}
	
	Here $t(G)>0$ by Mantel's theorem. To see why the two bounds
	differ, let $n=6m$ with $m\ge4$ and $b=m+1$. In
	Section~\ref{sec:stability} we construct a graph $G$ with $q=0$
	and $\delta=\Theta(n^{-2})$ such that $\dist(G,\pr_n)=3$ and
	$\dist(G,S_{b,n})\ge n/2+2$.
	Appendix~\ref{sec:upper} gives an elementary proof of
	Conjecture~\ref{conj:cfs} for $0<n/4-b\le n/200$.
	This interval is ten times as wide as the one in
	\cite{CFS}.
	
	\paragraph{Proof outline.}
	Suppose first that $e(G)=t_2(n)$, $b(G)\le b$ and
	$0<t(G)\le t(S_{b,n})$. A sampling estimate implies that every induced
	subgraph on at most seven vertices is a prism blow-up, except
	possibly when $n=5$ or $9$. We treat these two orders directly.

	Section~\ref{sec:reduction} uses this argument to identify $S_{b,n}$
	and handles $q>0$ by repeatedly deleting an edge of maximum codegree.
	Section~\ref{sec:certificate} proves the sampling estimate by a flag
	algebra calculation with an integer certificate. In
	Section~\ref{sec:stability} we choose a triangle for which few pairs
	violate the required adjacencies and deduce the two stability bounds.
	
	\paragraph{Notation.}
	All graphs are finite and simple. We use $[k]=\{1,\ldots,k\}$ for
	positive integers $k$. For a graph $G$, we write $V(G)$ for its
	vertices and $E(G)$ for its edges. For $A\subseteq V(G)$, let $G[A]$
	denote the subgraph induced by $A$. A vertex $v$ has neighborhood $N_G(v)$ and
	degree $d_G(v)=|N_G(v)|$. Distinct vertices $u,v$ have \emph{codegree}
	$d_G(u,v)=|N_G(u)\cap N_G(v)|$. We drop the subscript $G$ when
	there is no ambiguity. Two disjoint vertex sets are \emph{complete
		to one another} if every vertex of one is adjacent to every vertex
	of the other.
	
	\section{From local structure to the extremal graph}\label{sec:reduction}
	
	\subsection{Sampling and prism blow-ups}
	We call a map $\rho\colon V(J)\to V(\pr)$ a \emph{strong homomorphism}
	from a graph $J$ to $\pr$ if, for all distinct $u,v\in V(J)$,
	$uv\in E(J)$ if and only if $\rho(u)\rho(v)\in E(\pr)$.
	We require neither injectivity nor surjectivity. This represents $J$
	as a prism blow-up with classes $\rho^{-1}(x)$, $x\in V(\pr)$.
	Conversely, mapping each class to its vertex of $\pr$ gives a strong homomorphism~(see \cite[p.~144]{PST}).
	
	For a tuple $(x_0,\ldots,x_{k-1})$ of vertices of $G$, define its
	\emph{sample graph} on the positions $0,\ldots,k-1$ by joining $i$
	and $j$ if and only if $x_ix_j\in E(G)$. Repeated entries correspond
	to distinct nonadjacent vertices with the same neighborhood.
	Choose $X_0,\ldots,X_6$ independently and uniformly from $V(G)$,
	with replacement, and let $\mathbf J$ be their sample graph.
	Write $P(G)$ for the probability that $\mathbf J$ is not a prism
	blow-up. The probability that positions $0,1,2$ span a triangle is
	$p=6t(G)/n^3$, since each triangle has six orderings.
	
	Let $z=(n\bmod 2)/n^2$ and $f(x)=6x^2(1-4x)$ for $1/6\le x\le1/4$.
	Then $4t_2(n)/n^2=1-z$ and $f(b/n)=6t(S_{b,n})/n^3$.
	Lemma~\ref{lem:sample} is the only computer-assisted step.
	
	\begin{lemma}\label{lem:sample}
		Suppose that $|V(G)|=n$, $e(G)=t_2(n)$ and $z\le1/121$.
		For every $x\in[1/6,1/4]$ with $b(G)\le nx$, we have
		$
		P(G)\le 4\cdot10^7|p-f(x)|.
		$
	\end{lemma}
	
	We now relate $P(G)$ to edit distance. For sets $A,B$, write
	$A\mathbin{\triangle}B$ for their symmetric difference.
	
	\begin{lemma}\label{lem:anchor}
		Suppose that $G$ has order $n$ and $b(G)\le b$. If $p>0$, there
		is a prism blow-up $H$ on $V(G)$ with $1\le |U_i|\le b$ for
		$i=1,2,3$ such that
		\[
		|E(G)\mathbin{\triangle}E(H)|\le\frac{n^2P(G)}{2p}.
		\]
	\end{lemma}
	\begin{proof}
		For an ordered triangle $A=(a_1,a_2,a_3)$ of $G$, call an ordered
		pair $(u,v)\in V(G)^2$ \emph{bad for $A$} if the sample graph of
		$(a_1,a_2,a_3,u,v)$ is not a prism blow-up. A strong homomorphism
		from $\mathbf J$ to $\pr$ restricts to one on the first five
		positions. Hence the probability that $(X_0,X_1,X_2)$ is an ordered
		triangle and $(X_3,X_4)$ is bad for it is at most $P(G)$.
		Conditional on the first three positions spanning a triangle,
		the triangle is uniform among all ordered triangles, and the pair
		is independent and uniform on $V(G)^2$. The average number of bad
		pairs per ordered triangle is therefore at most $n^2P(G)/p$.
		
		Fix an ordered triangle $A$ with at most this many bad pairs and
		let $A^*=\{a_1,a_2,a_3\}$. Under any strong homomorphism to $\pr$,
		the three positions of $A$ map to a triangle. By symmetry we may
		label their classes $U_1,U_2,U_3$, respectively. The six vertices
		of $\pr$ have distinct sets of neighbors on this triangle. We
		therefore assign each $v\in V(G)$ to a class as follows.
		\[
		v\in
		\begin{cases}
		U_i &\text{if }N(v)\cap A^*=A^*\setminus\{a_i\},\\
		V_i &\text{if }N(v)\cap A^*=\{a_i\},\\
		V_1 &\text{if }|N(v)\cap A^*|\in\{0,3\}.
		\end{cases}
		\]
		The last choice is arbitrary, since no prism vertex has zero or
		three neighbors on a triangle. Each $U_i$ contains $a_i$ and lies
		in the common neighborhood of the other two vertices of $A$, so
		$1\le |U_i|\le b$.
		
		Let $H$ be the prism blow-up with these classes. If $(u,v)$ is
		not bad for $A$, the sample graph of $(a_1,a_2,a_3,u,v)$ admits a
		strong homomorphism to $\pr$. Once the first three images are fixed
		as above, the neighbors of $u$ and $v$ on $A^*$ determine the last
		two images. Hence $uv\in E(G)$ if and only if $uv\in E(H)$. Each
		edge in $E(G)\mathbin{\triangle}E(H)$ thus gives two bad ordered
		pairs, proving the bound.
	\end{proof}
	
	For a prism blow-up $H$ of order $n$, let $u_i=|U_i|$, $v_i=|V_i|$,
	$d_i=u_i-v_i$, and $s_i=(u_i+v_i)/2$ for $i=1,2,3$.
	Then $\sum_{i\in[3]} s_i=n/2$ and
	$e(H)=\sum_{1\le i<j\le 3}(u_iu_j+v_iv_j)+\sum_{i\in[3]} u_iv_i$.
	Completing the square gives, for every permutation $(i,j,k)$ of
	$(1,2,3)$,
	\begin{equation}\label{eq:edges}
	4e(H)-n^2=4d_i d_j-(d_k-d_i-d_j)^2.
	\end{equation}
	Counting triangles in the two layers gives
	\begin{equation}\label{eq:triangles}
	\begin{aligned}
	t(H)&=u_1u_2u_3+v_1v_2v_3=2s_1s_2s_3+\half(s_1d_2d_3+s_2d_1d_3+s_3d_1d_2).
	\end{aligned}
	\end{equation}
	
	\begin{proposition}\label{prop:prism}
		Let $H$ be a prism blow-up of order $n$ in which each class has size
		at most $b$, where $n/6\le b<n/4$. Let $G$ be a spanning subgraph
		of $H$ with $e(G)=t_2(n)+q$ for some $q\ge0$.
		Then
		\[
		t(G)\ge b^2(n-4b)+\frac n4 q+\left(\frac n4-b\right)(e(H)-e(G)).
		\]
		If $b$ is an integer, then $t(G)=b^2(n-4b)$ if and only if
		$G=H\cong S_{b,n}$.
	\end{proposition}
	\begin{proof}
		Let $D=e(H)-e(G)$. By~\eqref{eq:edges}, $4d_i d_j\ge 4e(H)-n^2\ge4(q+D)-1$.
		Since $d_i d_j$ is an integer, $d_i d_j\ge q+D$ whenever $i\ne j$.
		
		Since $\sum_i s_i=n/2>2b$ and $s_i\le b$, any two averages sum
		to more than $b$. If two of them, say $s_1,s_2$, are less than $b$,
		replace them by $b$ and $s_1+s_2-b$. Both remain positive and their
		product decreases by $(b-s_1)(b-s_2)$. Repeating this step gives
		$s_1s_2s_3\ge b^2(n/2-2b)$, with equality only when two averages
		equal $b$.
		By~\eqref{eq:triangles}, $t(H)\ge b^2(n-4b)+n(q+D)/4$.
		Each deleted edge destroys at most $b$ triangles, which proves the
		bound for $G$.
		
		If $t(G)=b^2(n-4b)$, then $q=D=0$ and two of the $s_i$ equal $b$.
		For each of these two indices, both classes have size $b$. By
		\eqref{eq:edges}, the two remaining classes differ in size by at most
		one. Thus $G=H\cong S_{b,n}$.
	\end{proof}
	
	\subsection{The boundary case and proof of the main theorem}
	A cut $(X,Y)$ partitions $V(G)$ into two sets. An edge is
	\emph{internal} if both ends lie in the same part and \emph{crossing}
	otherwise. A pair $xy$ with $x\in X$, $y\in Y$, and $xy\notin E(G)$
	is a \emph{missing edge} across the cut.
	Erd\H{o}s, Faudree, Pach, and Spencer~\cite[Lemma~2.1]{EFPS}
	used a neighborhood cut for triangle-free graphs.
	For general graphs, we adapt Conlon, Fox, and Sudakov's
	argument~\cite[Lemma~2.1]{CFS}. The integrality of the degrees gives
	the same bound for even and odd $n$.
	
	\begin{lemma}\label{lem:cut}
		Every graph $G$ of order $n$ with $e(G)\ge t_2(n)$ admits a
		cut with at most $6t(G)/n$ internal edges.
	\end{lemma}
	\begin{proof}
		For $v\in V(G)$, let $q_v$ count the edges internal to the parts of
		$(N(v),V(G)\setminus N(v))$. An edge $xy$ contributes to $q_v$ if
		$v$ is adjacent to both or to neither of $x,y$. There are
		$n-d(x)-d(y)+2d(x,y)$ such vertices $v$. Summing over all edges
		and using $\sum_{xy\in E(G)}d(x,y)=3t(G)$ gives
		\[
		\sum_{v\in V(G)}q_v=6t(G)+ne(G)-\sum_{v\in V(G)}d(v)^2.
		\]
		By Khad\v{z}iivanov~\cite[Lemma~4]{K}, $\sum_v d(v)^2\ge ne(G)$.
		To see this, note that each integer $d(v)$ satisfies
		$(d(v)-\lfloor n/2\rfloor)(d(v)-\lceil n/2\rceil)\ge0$.
		Summing over $v$ and using $\sum_v d(v)=2e(G)$ yields
		$\sum_v d(v)^2\ge 2ne(G)-nt_2(n)\ge ne(G)$. Thus some $v$ satisfies
		$q_v\le6t(G)/n$.
	\end{proof}
	
	\begin{proposition}\label{prop:boundary}
		Let $b\ge1$ be an integer and let $G$ be a graph on $n=4b+1$ vertices.
		If $e(G)=t_2(n)$, $b(G)\le b$, and $G\not\cong\T(n)$, then either
		$G\cong S_{b,n}$ or $t(G)\ge bn/4$.
	\end{proposition}
	\begin{proof}
		Suppose that $t(G)<bn/4$. By Mantel's theorem, $G$ contains a triangle.
		If $b=1$, each of the two remaining vertices has at most one neighbor
		on this triangle. As $e(G)=6$, these two vertices are adjacent and
		each has exactly one neighbor on the triangle. Their neighbors on the
		triangle are distinct, since $t(G)<5/4$. Thus $G\cong S_{1,5}$.
		
		Let $b\ge2$. By Lemma~\ref{lem:cut}, some cut has
		$k<3b/2$ internal edges. We have
		$k>0$ since $G$ contains a triangle. The parts have sizes $2b-h$
		and $2b+1+h$ for some integer $h\ge0$. Subtracting the number of
		crossing edges from the product of the part sizes gives $k-h(h+1)$
		missing edges across the cut.
		
		For each internal edge, at most $b$ vertices in the opposite part
		are adjacent to both endpoints. For every other vertex in that part,
		record one missing edge between that vertex and an endpoint. Two disjoint
		internal edges in the same part would give disjoint collections
		of missing edges. Hence $k\ge h(h+1)+2(b-h)\ge2b$, a contradiction.
		
		If we choose an internal edge in each part, the two collections
		have sizes at least $b-h$ and $b+1+h$. Their intersection is a
		matching on the four endpoints, since each collection uses each
		opposite vertex at most once. Hence $k\ge2b-1\ge3b/2$, again a
		contradiction. Finally, an internal triangle would account
		for at least $3(b-h)/2$ missing edges, since each missing edge can
		be counted for at most two edges of the triangle. This would give
		$k\ge3b/2+h(h-1/2)\ge3b/2$.
		
		Thus the internal edges meet pairwise and contain no triangle.
		They form a star, since an edge meeting two intersecting edges but
		avoiding their common endpoint would complete a triangle.
		Deleting the center $v$ leaves two independent sets of sizes
		$2b-j$ and $2b+j$ for some integer $j$. Let $x\ge y$ be the
		numbers of neighbors of $v$ in the two sets. Both are positive
		since every triangle contains $v$. The number of missing edges is
		$(2b-j)(2b+j)-(t_2(n)-x-y)=x+y-2b-j^2$.
		If $x\ge b+1$, each of the $y$ neighbors on one side is nonadjacent
		to at least $x-b$ of the $x$ neighbors on the other, by the book bound.
		This is impossible, since
		\[
		y(x-b)-(x+y-2b)=(y-1)(x-b-1)+b-1>0.
		\]
		Thus $x,y\le b$. The inequality $x+y-2b-j^2\ge0$ forces $x=y=b$
		and $j=0$, with no missing edges. Hence $G$ consists of $K_{2b,2b}$
		and one extra vertex adjacent to $b$ vertices in each part.
		This is $S_{b,4b+1}$.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:main}]
		Suppose first that $q=0$.
		Assume $t(G)\le t(S_{b,n})$. We will prove that $G\cong S_{b,n}$.
		If $z>1/121$, then $n$ is odd and $n<11$. The only admissible pairs
		$(n,b)$ are $(5,1)$ and $(9,2)$. In both cases $n=4b+1$ and
		$b^2(n-4b)=b^2<bn/4$, so Proposition~\ref{prop:boundary} applies.
		
		Now let $z\le1/121$. By Mantel's theorem and the assumed bound on
		$t(G)$, we have $0<p\le f(b/n)$. Since $f$ is continuous and
		$f(1/4)=0$, some $x\in[b/n,1/4)$ satisfies $f(x)=p$.
		Then $b(G)\le b\le nx$, so Lemma~\ref{lem:sample} gives $P(G)=0$.
		By Lemma~\ref{lem:anchor}, $G$ is a prism blow-up with $1\le u_i\le b$.
		
		If all three $v_i$ are positive, then each is at most $b$, since an
		edge between the other two classes of that layer has $v_i$ common
		neighbors. Otherwise $v_i=0$ for some $i$, so $d_i>0$. By
		\eqref{eq:edges}, $4d_i d_j\ge-1$ for $j\ne i$, whence
		$d_i d_j\ge0$ by integrality. Thus $v_j\le u_j\le b$ for all $j$.
		In either case Proposition~\ref{prop:prism}, with $H=G$, gives
		$G\cong S_{b,n}$.
		
		Now suppose that $q>0$.
		Delete an edge of maximum codegree at each step until the remaining
		graph $H$ has $t_2(n)$ edges. We cannot have $H\cong\T(n)$, since
		any additional edge would lie in at least $\lfloor n/2\rfloor>b$
		triangles.
		Let $a=\max\{\lceil n/6\rceil,b(H)\}$ and $\phi(u)=u^2(n-4u)$.
		Before each deletion the current graph contains $H$ and has
		at least $t_2(n)+1$ edges. Its book number is at least $b(H)$ and exceeds
		$n/6$ by Edwards' bound~\cite{Edwards}. Thus each deletion
		destroys at least $a$ triangles. Since $n/6\le a\le b$, the
		threshold case gives $t(G)\ge t(H)+qa\ge\phi(a)+qa$.
		
		Let $A=a-n/6$ and $B=b-n/6$. Then $0\le A\le B$ and
		\[
		\phi(a)-\phi(b)=(b-a)\bigl[n(A+B)+4(A^2+AB+B^2)\bigr].
		\]
		Edwards' bound applied to $G$ gives $q\le nB/2+1/4$. If $a<b$, then
		$B\ge1$, so $q<nB$ and $\phi(a)+qa>\phi(b)+qb$.
		If $a=b$, equality would force $H\cong S_{b,n}$. We show that
		no edge can be added to $S_{b,n}$ without violating the book bound.
		If $s\ge2$, two vertices in the same class have at least $2b$ common
		neighbors. Two nonadjacent
		vertices in distinct classes lie in $U_i,V_j$ for some $i\ne j$ and
		have $|U_j|+|V_i|\ge b+1$ common neighbors. In both cases the new
		edge lies in more than $b$ triangles.
		If $s=1$, use the description of $S_{b,n}$ in
		Proposition~\ref{prop:boundary}. An edge added within a part of
		$K_{2b,2b}$ lies in at least $2b$ triangles. An edge from the extra
		vertex to one part raises the codegree of each of its edges to the
		other part from $b$ to $b+1$. Thus equality is impossible for $q>0$.
		The counts for $S_{b,n}$ establish the converse.
	\end{proof}
	
	\section{The sampling estimate}\label{sec:certificate}
	
	Under the assumptions of Lemma~\ref{lem:sample}, we estimate the
	expectation of a function of $\mathbf J$ in two ways. We first
	condition on some of the sampled vertices to obtain an upper bound
	in terms of $|p-f(x)|$. We then average over all labelings to obtain
	a lower bound in terms of $P(G)$. The conditional argument uses Razborov's flag
	algebra method~\cite{Razborov}. Since we sample with replacement,
	the counting identities hold exactly for every $n$.
	
	\subsection{The sampling argument}
	Denote by $\Pr$ the probability and by $\E$ the expectation.
	Let $A_{ij}$ be the indicator of the edge
	$ij$ in $\mathbf J$ and $\Delta_{uvw}=A_{uv}A_{uw}A_{vw}$ the
	indicator of a triangle. Let $1\le r\le6$. We call the first $r$ vertices of
	$\mathbf J$ the \emph{roots} and fix a labeled graph
	on these vertices. Let $F$
	indicate that the roots induce this graph. We condition on the
	sampled vertices $\mathbf X=(X_0,\ldots,X_{r-1})$ at the roots.
	Given $\mathbf X$, the samples on disjoint sets of vertices
	outside the roots are independent.
	
	For a prescribed root edge $ij$ and a new vertex $w$, let
	$D_{ij}(w)=x-A_{iw}A_{jw}$. When $F=1$, its conditional mean is
	$x-d_G(X_i,X_j)/n\ge0$ by the book bound.
	Let $L,R$ be disjoint ordered blocks of new vertices with
	$|L|=|R|\in\{1,2\}$. Let $Y_L$ be an integer-valued function of the
	edges within $L$ and between $L$ and the roots. Apply the same function
	to $R$ to obtain $Y_R$. Conditional on $\mathbf X$, these variables
	are independent with the same distribution. Hence
	$\E[Y_LY_R\mid\mathbf X]=(\E[Y_L\mid\mathbf X])^2$.
	
	For a single vertex $u$, write $Y_u=Y_{(u)}$. If $Y_u$ takes
	values in $\{-1,1\}$, its conditional mean is the average of $n$
	signs. For every $\sigma\colon V(G)\to\{-1,1\}$, the sum of the
	signs has the same parity as $n$. Thus
	\begin{equation}\label{eq:parity}
	\left(\frac1n\sum_{v\in V(G)}\sigma(v)\right)^2
	\ge\frac{n\bmod 2}{n^2}=z.
	\end{equation}
	For a vertex $w$ outside the roots, let $B_w=1-2A_{0w}$. By
	\eqref{eq:parity}, the square of its conditional mean
	$1-2d_G(X_0)/n$ is at least $z$.
	
	A \emph{row} of the certificate is $F$ times an expression in
	Table~\ref{tab:rows}. Each row uses at most seven vertices.
	The blocks and the other new vertices are disjoint and avoid the
	roots. In type~2 a root edge may occur several times, each time
	with a different $w_\ell$. Type~4 requires $01$ to be a prescribed
	root edge. Type~6 uses the same sign function at $u$ and $v$.
	
	\begin{table}[htbp]
		\centering
		\caption{Distinct rows used across all six intervals, grouped by
			type.}\label{tab:rows}
		\small
		\renewcommand{\arraystretch}{1.16}
		\begin{tabular}{crl}
			\toprule
			Type & Rows & Factor multiplying $F$\\
			\midrule
			0 & 45  & $2A_{uv}-1+z$\\
			1 & 15  & $\Delta_{uvw}-f(x)$\\
			2 & 115 & $-\prod_{\ell=1}^{h}D_{i_\ell j_\ell}(w_\ell)$, \quad $1\le h\le3$\\
			3 & 539 & $-Y_LY_R$\\
			4 & 151 & $-Y_LY_R D_{01}(w)$\\
			5 & 86  & $-Y_LY_R(B_uB_v-z)$\\
			6 & 146 & $z-Y_uY_v$, \quad $Y_u,Y_v\in\{-1,1\}$\\
			\bottomrule
		\end{tabular}
	\end{table}
	
	The new vertices are independent of the roots. Since
	$\E A_{uv}=2t_2(n)/n^2=(1-z)/2$ and $\E\Delta_{uvw}=p$, rows of
	types 0 and 1 have means $0$ and $(p-f(x))\E F$, respectively.
	The remaining rows have nonpositive mean. For types 2--4, the
	factors $D_{ij}$ and the product $Y_LY_R$ have nonnegative
	conditional means on $F=1$. They depend on disjoint blocks, so
	their conditional means multiply. For type~5, $B_uB_v-z$ has
	nonnegative conditional mean by~\eqref{eq:parity} and is conditionally
	independent of $Y_LY_R$. For type~6 apply~\eqref{eq:parity} to $Y_u$.
	
	For example, one row of type~6 prescribes a path with edges $01,02$.
	Set $Y_u=1$ if $u$ has at most one neighbor among the roots and
	$Y_u=-1$ otherwise. If $F=1$ and $a$ vertices have sign $1$, the
	conditional mean of this row is $z-(2a-n)^2/n^2$.
	
	An \emph{orbit} $\Orb$ consists of all distinct labelings of a graph
	on $\{0,\ldots,6\}$. Call it \emph{supported} if its members are
	prism blow-ups and \emph{unsupported} otherwise.
	For a labeled graph $J$, let $R_i(J;x,z)$ be the value of row $i$.
	Its orbit sum $C_i(\Orb;x,z)=\sum_{J\in\Orb}R_i(J;x,z)$ involves
	only the monomials $1,x,x^2,x^3,z$ by Table~\ref{tab:rows}.
	
	The six intervals in Table~\ref{tab:blocks} cover $[1/6,1/4]$.
	On each interval $[\ell,h]$, write $x=\ell+(h-\ell)y$ and $z=w/121$,
	where $0\le y,w\le1$. Let $\B_{a,j}(y)=\binom{a}{j}y^j(1-y)^{a-j}$
	be the Bernstein basis polynomial of degree $a$ and index $j$.
	The certificate gives a list $\mathcal L$ of integer tuples
	$(i,a,c,j,k,\mu)$ for this interval. Here $i$ is a row index,
	$0\le j\le a\le3$, and $0\le k\le c\le1$. For rows of types 2--6
	we require $\mu\ge0$. Define
	\[
	Z(J)=\sum_{(i,a,c,j,k,\mu)\in\mathcal L}
	\mu\,\B_{a,j}(y)\B_{c,k}(w)\,R_i(J;x,z).
	\]
	Let $C(\Orb;y,w)=\sum_{J\in\Orb}Z(J)$ and let $U$ be the sum of
	$|\mu|$ over tuples whose row has type~1. Each list has $U>0$.
	We verify below that for every $y,w\in[0,1]$,
	\begin{equation}\label{eq:margin}
	\begin{aligned}
	C(\Orb;y,w)&=0 &&\text{if $\Orb$ is supported},\\
	C(\Orb;y,w)&\ge |\Orb|U/K &&\text{if $\Orb$ is unsupported}.
	\end{aligned}
	\end{equation}
	
	\begin{proof}[Proof of Lemma~\ref{lem:sample} assuming~\eqref{eq:margin}]
		Choose an interval containing $x$. The weights on rows of types
		2--6 are nonnegative, and rows of type~0 have mean zero. Thus only
		type~1 can contribute a positive term to $\E Z(\mathbf J)$.
		Each such row has mean bounded in absolute value by $|p-f(x)|$.
		Since the Bernstein factors lie in $[0,1]$, we get
		$\E Z(\mathbf J)\le U|p-f(x)|$.
		
		Since the vertices are sampled independently and uniformly,
		all labeled graphs in the same orbit occur with equal probability. Averaging over each orbit and
		using~\eqref{eq:margin} gives
		\[
		\E Z(\mathbf J)=\sum_{\Orb}\Pr(\mathbf J\in\Orb)
		\frac{C(\Orb;y,w)}{|\Orb|}\ge \frac{U}{K}P(G).
		\]
		Combining the bounds proves the lemma.
	\end{proof}
	
	\subsection{Exact verification}
	We check~\eqref{eq:margin} by comparing eight integer coefficients
	for each orbit and interval. Substitute $y=u/(1+u)$ and $w=v/(1+v)$
	with $u,v\ge0$. For a tuple $(i,a,c,j,k,\mu)$, the contribution of
	a monomial $\gamma x^d z^e$ in $C_i$ to $(1+u)^3(1+v)C(\Orb;y,w)$ is
	\[
	\gamma\mu\binom aj\binom ck
	\frac{u^jv^{k+e}}{121^e}
	(\ell+hu)^d(1+u)^{3-a-d}(1+v)^{1-c-e}.
	\]
	The verifier checks $a+d\le3$ and $c+e\le1$ for each nonzero term.
	Let $W$ be the least common multiple of the denominators of $\ell,h$
	in lowest terms. Multiplying by $L_0=121W^3$ clears all denominators.
	Write $H_{ij}(\Orb)$ for the resulting coefficient of $u^iv^j$.
	Returning to $y,w$ gives
	\[
	L_0 C(\Orb;y,w)=\sum_{i=0}^3\sum_{j=0}^1
	H_{ij}(\Orb)y^i(1-y)^{3-i}w^j(1-w)^{1-j}.
	\]
	By continuity the identity holds on the entire closed square.
	All basis functions are nonnegative there. Expanding
	$(y+(1-y))^3(w+(1-w))$ gives the coefficient $\binom3i$ of the
	constant function $1$ at index $(i,j)$. Thus~\eqref{eq:margin}
	follows from these eight comparisons for $0\le i\le3$ and $0\le j\le1$.
	\begin{equation}\label{eq:integer}
	\begin{aligned}
	H_{ij}(\Orb)&=0 &&\text{if $\Orb$ is supported},\\
	K H_{ij}(\Orb)&\ge L_0|\Orb|U\binom3i &&\text{if $\Orb$ is unsupported}.
	\end{aligned}
	\end{equation}
	
	\begin{table}[htbp]
		\centering
		\caption{Coefficient checks for $0\le z\le1/121$. The last column
			gives the least integer $K$ satisfying~\eqref{eq:integer} for the
			supplied list on $[\ell,h]$.}
		\label{tab:blocks}
		\small
		\renewcommand{\arraystretch}{1.1}
		\begin{tabular}{ccrrrrr}
			\toprule
			$\ell$ & $h$ & Rows & Tuples & Zero & Positive & Least $K$\\
			\midrule
			$1/6$    & $7/40$   & 737 & 2068 & 400 & 7952 & $39\,618\,014$\\
			$7/40$   & $37/200$ & 515 & 1405 & 400 & 7952 & $29\,005\,426$\\
			$37/200$ & $1/5$    & 639 & 1821 & 400 & 7952 & $7\,638\,950$\\
			$1/5$    & $11/50$  & 681 & 1967 & 400 & 7952 & $261\,378$\\
			$11/50$  & $6/25$   & 341 & 1064 & 400 & 7952 & $814\,389$\\
			$6/25$   & $1/4$    & 322 & 1046 & 400 & 7952 & $1\,013\,331$\\
			\bottomrule
		\end{tabular}
	\end{table}
	The verification program partitions the $2^{21}$ labeled graphs
	on seven vertices into $1044$ orbits. Enumerating all $6^7$ maps into
	$V(\pr)$ identifies $50$ supported orbits. For each of the $1097$
	rows, the verifier computes the orbit sums $C_i$. It then
	checks~\eqref{eq:integer} on each interval. By Table~\ref{tab:blocks},
	the largest required value of $K$ is $39\,618\,014<4\cdot10^7$.
	This proves~\eqref{eq:margin} and hence
	Lemma~\ref{lem:sample}.
	
	\paragraph{Construction and verification.}
	For fixed rows and degrees, the coefficient equalities and sign
	conditions are linear in the multipliers. We found a sparse solution
	by numerical optimization, rounded the free coordinates, and solved
	the equalities for the pivot coordinates over the rationals.
	Clearing denominators gave the integer multipliers.
	
	The supplement contains the certificate \texttt{cert.json} and two
	independent programs for checking it in exact arithmetic. The first
	uses all permutations and the substitution above. The second uses
	adjacent transpositions and multiplies homogeneous polynomials.
	Both require Python and a C++17 compiler. Run the following commands
	in the directory containing the certificate.
	\begin{quote}
		\ttfamily\small
		python3 verify.py\\
		python3 audit/independent.py cert.json
	\end{quote}
	The file \texttt{README.md} gives the data format and expected output.
	
	\section{Stability}\label{sec:stability}
	
	We use the class sizes and differences from Section~\ref{sec:reduction}.
	Recall that $s=n-4b$.
	The next lemma controls the rounding error when the triangle count
	is close to the minimum.
	
	\begin{lemma}\label{lem:gap}
		Under the hypotheses of Theorem~\ref{thm:main}, suppose that $q=0$
		and $G$ is a prism blow-up. If $G\not\cong S_{b,n}$, then
		$t(G)-b^2s\ge s/4$.
	\end{lemma}
	\begin{proof}
		By Mantel's theorem, $G$ contains a triangle. Take its layer as the
		first layer. The argument for $q=0$ in Theorem~\ref{thm:main} shows that all six classes
		have size at most $b$ and $d_i d_j\ge0$ for $i\ne j$. Thus each
		$s_i\ge n/2-2b=s/2$. By the product bound in the proof of
		Proposition~\ref{prop:prism}, $2s_1s_2s_3\ge b^2s$. If some $d_i d_j$ is positive, it is at least
		one and contributes at least $s/4$ in~\eqref{eq:triangles}.
		
		Otherwise, at least two averages, say $s_1,s_2$, are less than $b$.
		Indeed, two averages equal to $b$ would force $G\cong S_{b,n}$
		by~\eqref{eq:edges}. Replacing $s_1,s_2$ by $b,s_1+s_2-b$ decreases
		$2s_1s_2s_3$ by $2s_3(b-s_1)(b-s_2)\ge s/4$, since the positive
		differences are at least $1/2$. The same product bound gives
		$2b(s_1+s_2-b)s_3\ge b^2s$, as desired.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:stability}]
		We first consider the case $q=0$. If $\delta=0$, the result
		follows from Theorem~\ref{thm:main}. Henceforth take $\delta>0$.
		For $n\in\{5,9\}$, integrality gives $\delta\ge 1/\binom{n}{3}$.
		Since the edit distance between any two graphs of order $n$ is at most $\binom{n}{2}$, both bounds follow.

		For all remaining values of $n$, we have $z\le 1/121$. Let
		$R=n\sqrt{\delta}$. Since $p-f(b/n)=p\delta$, Lemma~\ref{lem:sample}
		gives $P(G)\le Kp\delta$. By Lemma~\ref{lem:anchor}, there is a
		prism blow-up $H$ on $V(G)$ with
		\begin{equation}\label{eq:close}
		|E(G)\mathbin{\triangle}E(H)|\le KR^2/2,\qquad
		|U_i|\le b\quad (i=1,2,3).
		\end{equation}
		This proves the first estimate. We also have $1=O(R)$. Indeed,
		if $KR^2/2\ge1$, then $R\ge\sqrt{2/K}$. Otherwise $G=H$, and
		Lemma~\ref{lem:gap} gives $\delta\ge1/(4b^2+1)$.
		
		Since $R\le n$, it remains to show that $\dist(H,S_{b,n})=O(nR)$.
		We may assume that $R/n$ is sufficiently small, since otherwise
		$\binom n2=O(nR)$. By~\eqref{eq:close}, $4e(H)-n^2=O(R^2)$, where
		$1=O(R)$.
		Each edit changes
		the triangle count by at most $n-2$. As $t(G)-b^2s=\delta t(G)=O(nR^2)$,
		we also have $t(H)=b^2s+O(nR^2)$.
		By~\eqref{eq:edges}, $d_i d_j\ge-C_0R^2$ for $i\ne j$ and some
		absolute constant $C_0$. Using $\sum_i s_i=n/2$ in
		\eqref{eq:triangles}, we obtain
		\begin{equation}\label{eq:product}
		s_1s_2s_3\le g(b)+O(nR^2),\qquad g(a)=a^2(n/2-2a).
		\end{equation}
		
		\smallskip
		\noindent\emph{Case 1. All three $v_i$ are at most $b+R$.}
		Let $B=b+R$, and permute the matched pairs of classes so that
		$s_1\ge s_2\ge s_3$. For $i=1,2,3$, let $\eta_i=B-s_i\ge0$.
		Using $\sum_{i\in[3]} s_i=n/2$, we obtain
		\[
		s_1s_2s_3-g(B)=B(\eta_1+\eta_2)(B-s_3)+\eta_1\eta_2s_3.
		\]
		Since $s_3\le n/6$, the right-hand side is at least
		$B(\eta_1+\eta_2)(B-n/6)$. On the other hand,
		$g'(a)=a(n-6a)$ gives $g(b)-g(B)=O(nR(B-n/6))$. By~\eqref{eq:product}
		and $B-n/6\ge R$, this also bounds $s_1s_2s_3-g(B)$ from above.
		Dividing by $B(B-n/6)$ gives $\eta_1+\eta_2=O(R)$, since $B\ge n/6$.
		For $i=1,2$, neither $u_i$ nor $v_i$ exceeds $B$ and their sum is
		$2B+O(R)$. Thus $u_i,v_i=b+O(R)$.
		
		In particular, $d_1,d_2=O(R)$, so~\eqref{eq:edges} gives $d_3=O(R)$.
		As $u_3+v_3=s+O(R)$, each of $u_3,v_3$ differs from $s/2$ by $O(R)$.
		Since $1=O(R)$, we can obtain the class sizes of $S_{b,n}$ by moving
		$O(R)$ vertices among the six classes. Only pairs incident with a
		moved vertex can change adjacency, so $\dist(H,S_{b,n})=O(nR)$.
		
		\smallskip
		\noindent\emph{Case 2. Some $v_i$ exceeds $b+R$.}
		Relabel the pairs so that $v_1\ge v_2\ge v_3$ and let $D=v_1-b>R$.
		We compare both $H$ and $S_{b,n}$ with $\T(n)$.
		For $j=2,3$, the bounds $d_1\le-D$ and $d_1d_j\ge-C_0R^2$ imply
		$-v_j\le d_j\le C_0R^2/D$. Hence $|d_j|\le v_2+O(R)$.
		Taking $k=1$ in~\eqref{eq:edges} gives
		$(d_1-d_2-d_3)^2=4d_2d_3+O(R^2)$, so $|d_1|\le4v_2+O(R)$. Thus
		\[
		n=2u_1-d_1+(2v_2+d_2)+(2v_3+d_3)\le n/2+8v_2+O(R).
		\]
		In particular, $v_2\ge n/32$ for $R/n$ sufficiently small.
		
		The classes $V_1,V_2,V_3$ span $v_1v_2v_3$ triangles in $H$.
		In $G$ at most $bv_2v_3$ triangles meet all three classes, by
		counting over edges between $V_2$ and $V_3$. By~\eqref{eq:close},
		$Dv_2v_3=O(nR^2)$. Since $v_2\ge n/32$, we get $v_3=O(R^2/D)$.
		The bound on $d_3$ then gives $w=u_3+v_3=2v_3+d_3=O(R^2/D)$.
		
		Removing $U_3\cup V_3$ leaves the complete bipartite graph between
		$U_1\cup V_2$ and $U_2\cup V_1$. Their sizes differ by $|d_1-d_2|$.
		We have $d_1+d_2=2(u_1+u_2)-n+w\le w$ since $u_i\le b$. Similarly,
		$d_1+d_2=n-w-2(v_1+v_2)\ge-4D-w$ since $v_i\le b+D$.
		Thus $d_1+d_2=O(D)$. Taking $k=3$ in~\eqref{eq:edges} gives
		\[
		(d_1-d_2)^2=2d_3(d_1+d_2)-d_3^2+O(R^2)=O(R^2),
		\]
		since $|d_3|\le w=O(R^2/D)$. Both $w$ and the difference in part
		sizes are $O(R)$. We obtain $\T(n)$ by adding back the $w$ vertices and moving
		$O(R)$ vertices between the two parts to balance their sizes.
		This requires $O(nR)$ edge additions and deletions.
		
		Every triangle of $H$ meets $U_3\cup V_3$, so
		$b^2s\le t(G)\le wn^2+O(nR^2)=O(n^2R)$. Since $b\ge n/6$, we get
		$s=O(R)$. In $S_{b,n}$, removing the two classes of total size $s$
		leaves $K_{2b,2b}$. Distributing these vertices as evenly as possible between the
		parts gives $\dist(S_{b,n},\T(n))=O(nR)$. The triangle inequality
		now gives $\dist(H,S_{b,n})=O(nR)$.
		
		Next, consider $q>0$.
		Delete any $q$ edges to obtain a graph $G_0$ with $t_2(n)$ edges.
		We have $G_0\not\cong\T(n)$, since any edge added to $\T(n)$
		would lie in more than $b$ triangles.
		Since $0<t(G_0)\le t(G)$, we have $1-b^2s/t(G_0)\le\delta$. Theorem~\ref{thm:main} gives $bq\le\delta t(G)$,
		and counting edge--triangle incidences gives $3t(G)\le b e(G)$.
		Thus $q\le\delta e(G)/3=O(\delta n^2)$. Adding these edits to
		the bounds for $G_0$ proves both estimates.

		Let $n=6m$ and $b=m+h$, where $m,h$ are positive integers with $m\ge4h$.
		Let $H$ be the prism blow-up with $|U_i|=m+h$ and $|V_i|=m-h$
		for $i=1,2,3$. For $h=1$, Bollob\'as and
		Nikiforov~\cite[Example~5]{BN} attribute this construction to
		Edwards~\cite{Edwards} and to Khad\v{z}iivanov and Nikiforov~\cite{KN}.
		Since $m-h\ge3h$, we may choose $X\subseteq U_1$ and
		$Y\subseteq V_1$ with $|X|=h$ and $|Y|=3h$. Let $G$ be the graph
		obtained from $H$ by deleting all edges between $X$ and $Y$.
		
		Since $e(H)=9m^2+3h^2$, we have $e(G)=t_2(n)$. No deleted edge
		lies in a triangle of $H$. Hence $b(G)=m+h$ and
		$t(G)=(m+h)^3+(m-h)^3=2m^3+6mh^2$. It follows that
		\[
		\delta=\frac{12mh^2+4h^3}{2m^3+6mh^2}
		=\Theta(h^2/m^2).
		\]
		
		We claim that $\dist(G,\pr_n)=3h^2$. Restoring the deleted edges
		gives the upper bound. For the lower bound, let $J$ be any prism
		blow-up on $V(G)$. Let $W$ consist of one vertex chosen independently
		and uniformly from each of the seven sets
		\[
		U_1\setminus X,\quad U_2,\quad U_3,\quad
		Y,\quad V_2,\quad V_3,\quad X.
		\]
		The first six vertices induce a prism in $G$. Their neighborhoods
		restricted to these six vertices are distinct and have size three,
		whereas the vertex in $X$ has only two neighbors among the six.
		Thus the seven vertices have distinct open neighborhoods in $G[W]$.
		In $J[W]$, two of them belong to the same class and hence have the
		same open neighborhood.
		
		It follows that $W$ contains both ends of some pair in
		$F=E(G)\mathbin{\triangle}E(J)$. The set $X$ has size $h$, and
		each of the other six sets has size at least $3h$. Hence any fixed
		pair lies in $W$ with probability at most $1/(3h^2)$. By the union
		bound, $1\le\sum_{e\in F}\Pr(e\subseteq W)\le |F|/(3h^2)$.
		Since $J$ was arbitrary, this proves the claim.
		
		Finally, $S_{b,n}$ is $3m$-regular. In $H$, the vertices in the
		two layers have degrees $3m+h$ and $3m-h$, respectively.
		Each vertex in $X$ loses $3h$ incident edges, and each vertex in
		$Y$ loses $h$. Thus every vertex in $X\cup Y$ has degree $3m-2h$
		in $G$. Each edit changes the degrees of its two endpoints by one.
		Hence
		\[
		2\dist(G,S_{b,n})\ge
		\sum_{v\in V(G)}|d_G(v)-3m|
		=4h\cdot 2h+(6m-4h)h=6mh+4h^2.
		\]
		Thus $\dist(G,S_{b,n})\ge3mh+2h^2$.
		Taking $h=1$ and letting $m\to\infty$, we have $\delta=\Theta(n^{-2})$.
		Increasing the first exponent would give $\dist(G,\pr_n)=o(1)$,
		and increasing the second would give $\dist(G,S_{b,n})=o(n)$.
		Both contradict the bounds above.
	\end{proof}
	
	\appendix
	\section{An elementary proof near the upper endpoint}\label{sec:upper}
	We first bound the number of vertices outside a largest induced
	bipartite subgraph of $G$. We then adapt the edge switches used by
	Conlon, Fox, and Sudakov~\cite[Claims~9 and~11]{CFS}.

	\begin{proposition}\label{prop:upper}
		Conjecture~\ref{conj:cfs} holds whenever $49n/200\le b<n/4$.
	\end{proposition}
	\begin{proof}
		Let $s=n-4b$. If $s=1$ and $e(G)=t_2(n)$, the result follows from
		Proposition~\ref{prop:boundary}, since $bn/4>b^2$. If $e(G)>t_2(n)$, no
		spanning subgraph with $t_2(n)$ edges is isomorphic to $\T(n)$ or
		$S_{b,n}$. Indeed, adding any edge to either graph violates the
		book bound, as shown at the end of the proof of Theorem~\ref{thm:main}.
		Thus for $s=1$ every such subgraph has more than $b^2$ triangles.
		Assume from now on that $2\le s\le n/50$, so $n\ge100$.
		
		\smallskip
		\noindent\emph{An induced bipartite subgraph of maximum order.}
		Let $G$ be any minimizer and let $T=t(G)$. Comparing $G$ with
		$S_{b,n}$ gives $T\le b^2s$. Write $g=n/2-b$ and
		$\kappa=n^2/4-t_2(n)\in\{0,1/4\}$.
		Choose disjoint independent sets $A,B$ maximizing $|A|+|B|$,
		with $|A|\ge|B|$. Let
		$C=V(G)\setminus(A\cup B)$ and $c=|C|$. We have $c>0$, since
		otherwise the edge count forces $G\cong\T(n)$. We first show that
		$c<7n/100$ and then improve this to $c<\min\{3n/100,2s\}$.
		
		By Lemma~\ref{lem:cut}, there is a partition $(X,Y)$ of $V(G)$ with
		at most $6T/n$ edges within its parts. Write $|X|=n/2+\xi$ and
		$|Y|=n/2-\xi$, with $\xi\ge0$. Let $Q$ count the nonadjacent pairs
		across $(X,Y)$. The edge count gives $Q+\xi^2\le M$, where
		$M=6T/n+\kappa$. Since $b<n/4$ and $s\le n/50$, we have
		$M<3n^2/400+1/4<g^2$, and hence $\xi<g$.
		
		As in~\cite[proof of Lemma~2.2]{CFS}, remove from $X$ all
		vertices with at most $(|Y|+b)/2$ neighbors in $Y$, and from $Y$
		all vertices with at most $(|X|+b)/2$ neighbors in $X$.
		Use the original degrees for both deletions. Any two
		remaining vertices in the same part had more than $b$ common
		neighbors in the opposite part. They are therefore nonadjacent.
		If we removed $x$ vertices from $X$ and $y$ from $Y$, maximality of
		$|A\cup B|$ gives $c\le u=x+y$.
		Each removed vertex from $X$ or $Y$ misses at least $(g-\xi)/2$
		or $(g+\xi)/2$ vertices in the opposite part, respectively. Hence
		\[
		u\le \frac{2Q}{g-\xi}+\frac{2Q}{g+\xi}
		\le \frac{4g(M-\xi^2)}{g^2-\xi^2}\le \frac{4M}{g}<g.
		\]
		Here $4M<3n^2/100+1<g^2$. At most $xy$ missing edges were counted
		twice. Subtracting these and completing the square in $\xi$ gives
		\[
		M\ge \xi^2+Q\ge \xi^2+\frac{gu}{2}+\frac{\xi(y-x)}2-xy
		\ge \frac{gu}{2}-\frac{u^2}{4}+\frac{3(x-y)^2}{16}.
		\]
		The function $gv/2-v^2/4$ is increasing for $v\in[0,g]$. Its value
		at $v=7n/100$ is at least $301n^2/40000$, while
		$M<300n^2/40000+1/4$. As $n\ge100$, this proves $c\le u<7n/100$.
		
		\smallskip
		\noindent\emph{Degree bounds.}
		We follow Conlon, Fox, and Sudakov's approach~\cite[Claims~1 and~4--7]{CFS}.
		Write $d_I(v)=|N_J(v)\cap I|$ for the degree of $v$ into $I$ in
		the current graph $J$, initially $G$. Each $v\in C$ has a neighbor
		in both $A$ and $B$, since otherwise we could enlarge $A\cup B$.
		For each $I\in\{A,B\}$, we claim that $d(v)\ge |I|$ for every
		$v\in V(G)\setminus I$. Otherwise, replace $N(v)$ by $I$ and
		denote the resulting graph by $G'$. Since $I$ is independent,
		this operation increases the number of edges without creating
		any new triangles. Hence $b(G')\le b$ and $t(G')\le t(G)$.
		Since $e(G')>t_2(n)$, Mantel's theorem implies that $G'$ contains
		a triangle. Delete an edge of this triangle to obtain a graph $H$.
		Then $e(H)\ge t_2(n)$ and $t(H)<t(G)$, so the minimality of $G$
		forces $H\cong\T(n)$. But then the deleted edge lies in at least
		$\lfloor n/2\rfloor>b$ triangles in $G'$, a contradiction.
		
		Thus $|B|-d_B(u)\le d_C(u)$ for $u\in A$, and similarly with
		$A,B$ interchanged. Fix $v\in C$ and let $p\le r$ be its degrees
		into the two parts. Both are at most $U=b+c$.
		Indeed, any neighbor $u$ of $v$ in $B$ misses at most $c$ vertices
		of $A$, so $d_A(v)-c\le d_G(u,v)\le b$. The other bound follows
		by symmetry. Also $p+r\ge |A|-(c-1)\ge h$, where $h=n/2-3c/2$.
		Each of the $p$ neighbors on one side is adjacent to at least $r-c$
		of the neighbors on the other. Hence at least $p(r-c)$ triangles contain
		$v$ and one vertex from each part.
		
		Suppose that $c\ge s/3$. Then $U\ge h/2+c$. Since $c<7n/100$,
		we have $h-U=g-5c/2>0$ and $h/2>c$. We claim that
		$p(r-c)\ge(h-U)(U-c)$.
		If $p\le h/2$, then $h-U\le p\le h/2\le U-c$. Hence
		\[
		p(r-c)\ge p(h-p-c)
		=(h-U)(U-c)+(p-h+U)(U-c-p)
		\ge(h-U)(U-c).
		\]
		If $p\ge h/2$, then
		$p(r-c)\ge(h/2)(h/2-c)\ge(h-U)(U-c)$.
		The second inequality uses the preceding identity at $p=h/2$.
		
		Summing over $v\in C$ counts each such triangle exactly once.
		Since $U-c=b$ and $T\le b^2s$, we obtain
		$c(g-5c/2)\le bs$ whenever $c\ge s/3$.
		We first show that $c<3n/100$. Otherwise, since $c<7n/100$
		and $s/3<3n/100$, the concavity of $c(n/4-5c/2)$ gives
		\[
		bs\ge c(g-5c/2)\ge c(n/4-5c/2)
		\ge \frac{21n^2}{4000}>\frac{n^2}{200},
		\]
		contrary to $bs\le n^2/200$.
		We now have $g-5c/2>7n/40$. If $c\ge2s$, then
		$bs\ge c(g-5c/2)>7ns/20>bs$, a contradiction.
		Hence $c<2s$.
		
		Let $D=A\cup B$. For a graph $J$ on $V(G)$, let $e_\times(J)$
		count the edges between $C$ and $D$, and $T'(J)$ the triangles
		meeting both sets. Each such triangle uses two of these edges, so
		$2T'(G)\le b e_\times(G)$. Both exchanges preserve the edge count.
		We use the book bound only in the original graph $G$.
		
		\smallskip
		\noindent\emph{First exchange.}
		Write $q_0=|A||B|-\sum_{u\in B}d_A(u)$ for the number of missing
		$A$--$B$ edges. Summing $|A|-d_A(u)\le d_C(u)$ over all $u\in B$
		gives $q_0\le e_\times(G)$. Make $A$ and $B$ complete to each other,
		then delete $q_0$ edges between $C$ and $D$. At each step,
		choose $v\in C$ and $I\in\{A,B\}$ maximizing $d_I(v)$ and delete
		an edge joining $v$ to $I$. Denote the resulting graph by $G_1$.
		
		Let $\ell=n/4-5c/2$. We claim that in $G_1$,
		$\ell\le d_I(v)\le b$ for every $v\in C$ and $I\in\{A,B\}$.
		We first prove the upper bound. Let $P$ be the maximum of the
		$2c$ degrees $d_I(v)$ in $G$. We may assume that $P>b$ and,
		by symmetry, that $d_A(v)=P$ for some $v\in C$.
		Since $d_B(v)\ge h-U\ge\ell$ and $b(G)\le b$, each neighbor
		of $v$ in $B$ is nonadjacent to at least $P-b$ neighbors of
		$v$ in $A$. Hence
		$
		q_0\ge \ell(P-b)\ge 2c(P-b).
		$
		The total excess of the $2c$ degrees over $b$ is at most
		$2c(P-b)$. Each deletion reduces this excess by one as long
		as it is positive. Thus all $2c$ degrees are at most $b$ in $G_1$.
		For the lower bound, recall that each of the $2c$ degrees is
		initially at least $h-U\ge\ell$. Since we always decrease a
		maximum degree, the minimum can decrease only when all $2c$
		degrees are equal. From then on, they differ by at most one.
		Since $e(G_1)=e(G)\ge t_2(n)$ and $G_1[D]$ is bipartite,
		their average in $G_1$ is at least
		\[
		\frac{t_2(n)-(n-c)^2/4-\binom{c}{2}}{2c}
		\ge \frac n4-\frac{3c}{8}.
		\]
		As $c\ge1$, the floor of this lower bound is at least $\ell$.
		This proves the claim.
		
		Each added edge creates at most $c$ triangles meeting $C$.
		Since $A$ and $B$ are now complete to one another, each deleted
		edge destroys at least $\ell$ such triangles. Indeed, its endpoint
		in $C$ has at least $\ell$ neighbors in the opposite part
		throughout the deletion process. Therefore,
		$
		T'(G_1)\le T'(G)-q_0(\ell-c).
		$
		Since $\ell-c>b/2$, $2T'(G)\le b e_\times(G)$, and
		$e_\times(G_1)=e_\times(G)-q_0$, we obtain
		$2T'(G_1)\le b e_\times(G_1)$.
		Moreover, $T'(G_1)\le T$, with strict inequality if $q_0>0$.
		
		\smallskip
		\noindent\emph{Second exchange.}
		For a graph $J$ on $V(G)$ in which $A$ and $B$ are independent and
		complete to one another, let $p_v=d_A(v)$ and $r_v=d_B(v)$ for
		$v\in C$. Following~\cite[p.~392]{CFS}, define
		\[
		2L(J)=-c e_\times(J)
		+\sum_{v\in C}\bigl[2p_vr_v+d_C(v)(p_v+r_v)\bigr]
		+\sum_{u\in D}d_C(u)^2.
		\]
		
		We claim that $L(J)\le T'(J)$. For an edge $uv$ with $u\in A$
		and $v\in C$, its endpoints have $r_v$ common neighbors in $B$ and
		at least $d_C(u)+d_C(v)-c$ in $C$. The analogous bound holds
		for $u\in B$ with $p_v$ in place of $r_v$. Summing the codegrees
		over the cut counts each triangle meeting both sets twice, while
		the lower bounds sum to $2L(J)$.
		
		Starting with $G_1$, choose any $v\in C$ and $I\in\{A,B\}$ with
		$d_I(v)<b$. Delete an edge inside $C$ and add a missing edge from
		$v$ to $I$. Repeat until all $2c$ degrees equal $b$. Call the result
		$G_2$.
		A missing edge is available because both parts have size at least
		$b$. Otherwise $e(G)\le |A||B|+cn\le3n^2/16+cn<t_2(n)$.
		To see that a deletion is possible, note that
		\[
		|A||B|+2bc\le (n-c)^2/4+2bc
		=n^2/4+c(c-2s)/4\le t_2(n).
		\]
		Indeed, $0<c<2s$ gives $c(c-2s)\le-1$ by integrality.
		Let $J$ be the current graph. As long as some $d_I(v)<b$, fewer
		than $t_2(n)$ edges of $J$ have at least one endpoint in $D$.
		Since $e(J)=e(G)\ge t_2(n)$, $J[C]$ contains an edge.
		
		Deleting an edge within $C$ decreases $2L(J)$ by at least
		$4\ell=n-10c$, because each endpoint has at least $\ell$ neighbors
		in each of $A$ and $B$. Adding an edge $uv$ with $u\in D$, $v\in C$
		increases $2L(J)$ by at most
		$-c+2b+d_C(v)+2d_C(u)+1\le 2b+2c+1$, since the degrees of $v$
		into $A$ and $B$ are at most $b$. As $n-2b-12c-1>7n/50-1>0$, each
		exchange strictly decreases $L(J)$.
		Let $L_2=L(G_2)$. Since $L_2\le L(G_1)\le T'(G_1)$ and
		$e_\times(G_1)\le e_\times(G_2)=2bc$, the first exchange gives
		\begin{equation}\label{eq:cap}
		L_2\le T,\qquad L_2\le b^2c.
		\end{equation}
		We have $L_2<T$ if either exchange changes the graph.
		
		\smallskip
		\noindent\emph{The size of $C$ and the equality case.}
		Let $e_2(C)=e(G_2[C])$. In what follows, all degrees are taken
		in $G_2$. Since $p_v=r_v=b$ for every $v\in C$ and
		$\sum_{v\in C}d_C(v)=2e_2(C)$, it follows from the definition
		of $L$ that
		\[
		2L_2=-2bc^2+2b^2c+4be_2(C)+\sum_{u\in D}d_C(u)^2.
		\]
		Since $e(G_2)\ge t_2(n)$, $e(G_2[D])\le(n-c)^2/4$, and
		$e_\times(G_2)=2bc$, we have
		$e_2(C)\ge t_2(n)-(n-c)^2/4-2bc$. Since $\sum_{u\in D}d_C(u)=2bc$,
		Cauchy--Schwarz bounds the sum of squares below by $4b^2c^2/(n-c)$.
		Substituting these bounds and using $s=n-4b$, we get
		\begin{equation}\label{eq:factored}
		L_2\ge b^2c+bc(s-c)k-2b\kappa,\qquad
		k=1-\frac{c}{2(n-c)}>\frac12.
		\end{equation}
		If $c<s$, then $c(s-c)k>1/2\ge2\kappa$, contradicting
		$L_2\le b^2c$. If $c>s$, the right-hand side of~\eqref{eq:factored}
		exceeds $b^2s$ by $b(c-s)(b-ck)-2b\kappa>0$, since $k<1$ and
		$b-c>1/2$. This contradicts~\eqref{eq:cap} and $T\le b^2s$.
		Thus $c=s$. For even $n$, $\kappa=0$ and~\eqref{eq:factored}
		gives $L_2\ge b^2s$. For odd $n$, the $4b$ degrees $d_C(u)$,
		$u\in D$, have half-integer mean $c/2$. Each differs from the mean
		by at least $1/2$, so $\sum_{u\in D}(d_C(u)-c/2)^2\ge b$.
		This improves the lower bound on $L_2$ by $b/2=2b\kappa$.
		In either case $b^2s\le L_2\le T\le b^2s$, so neither exchange
		changed the graph.
		
		We now follow the equality argument in~\cite[pp.~393--394]{CFS}.
		The sets $A$ and $B$ are complete to one another, and
		each vertex of $C$ has $b$ neighbors in each part. This accounts
		for all $cb^2=T$ triangles. Hence $G[C]$ is triangle-free and the
		endpoints of each edge in $C$ have disjoint neighborhoods in both
		$A$ and $B$. Let $|A|=2b+w$ and $|B|=2b-w$. Counting edges gives
		$e(G[C])\ge\lfloor c^2/4\rfloor+w^2$. Mantel's theorem now forces
		$w=0$ and $G[C]\cong\T(c)$.
		
		Let $U_3,V_3$ be the parts of $G[C]$, with $|U_3|\le |V_3|$.
		Both are nonempty since $c=s\ge2$. Adjacent vertices in $C$
		have complementary neighborhoods in each of $A,B$. Comparing
		all vertices of $U_3$ with one vertex of $V_3$ shows that they
		have the same neighborhoods $U_1$ in $A$ and $U_2$ in $B$.
		The vertices of $V_3$ then have neighborhoods $V_2=A\setminus U_1$
		and $V_1=B\setminus U_2$. These are the six classes in
		Figure~\ref{fig:prism}, so $G\cong S_{b,n}$.
	\end{proof}
	
	\section*{Acknowledgments}
	This work is supported by NSFC (12671401).

\end{document}